\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[expansion=false]{microtype}
\usepackage[a4paper,margin=29mm]{geometry}
\usepackage{mathtools,amssymb}
\usepackage{xcolor}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,
  urlcolor=blue!45!black,pdftitle={Finite quotients of residually finite permutation groups},pdfauthor={Yuankai Guo}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\numberwithin{equation}{section}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\End}{End}
\newcommand{\F}{\mathbb F}

\title[Finite quotients of permutation groups]{Finite quotients of residually finite\protect\\
permutation groups}
\author{Yuankai Guo}
\email[Yuankai Guo]{guoyk6@alumni.sysu.edu.cn}
\date{January 3, 2027}

\begin{document}
\begin{abstract}
For every infinite cardinal $\kappa$ we construct a locally finite
metabelian group $G$ of exponent six with least faithful permutation
degree $\kappa$. The minimum number of finite quotients separating
the elements of $G$ is $2^\kappa$, and this minimum is attained using
only quotients isomorphic to $S_3$. This gives a negative answer to
Bergman's Problem~20.15 in the Kourovka Notebook and shows that the
upper bound there is sharp. Over every field $K$, the group algebra
$K[G]$ admits a faithful representation of dimension $\kappa$, while
the minimum size of a separating family of finite-dimensional
representations is $2^\kappa$.
\end{abstract}
\maketitle

\section{Introduction}

For a group $G$, let $\mu(G)$ be the least cardinality of a set on
which $G$ acts faithfully. If $G$ is residually finite, put
\[
 r(G)=\min\Bigl\{|I|: G\hookrightarrow\prod_{i\in I} Q_i,\ 
                                \text{each }Q_i\text{ finite}\Bigr\}.
\]
Equivalently, $r(G)$ is the least size of a family of homomorphisms to
finite groups whose kernels have trivial intersection. We call such a
family \emph{separating}.

Let $\kappa$ be an infinite cardinal. If $r(G)\le\kappa$, then
$\mu(G)\le\kappa$, since a direct product of finite groups acts
faithfully on the disjoint union of the factors by left translation.
Bergman asks whether the converse holds for residually finite groups
\cite[Problem~20.15, p.~162]{KN}. This is the group case of
\cite[Question~9.1]{Bergman}, since every finite group embeds in a finite
symmetric group and $\kappa\cdot\aleph_0=\kappa$.

As noted in \cite{KN}, choosing one finite quotient for each nonidentity
element gives
\[
 r(G)\le |G|\le |\Sym(\kappa)|=2^\kappa
 \qquad\text{if }\mu(G)\le\kappa.
\]

\begin{theorem}\label{thm:main}
For each infinite cardinal $\kappa$ there is a residually finite,
locally finite metabelian group $G$ of exponent six such that
\[
                     \mu(G)=\kappa,\qquad r(G)=2^\kappa.
\]
The group admits a faithful transitive action of degree $\kappa$ and
a separating family of $2^\kappa$ epimorphisms onto $S_3$.
\end{theorem}

In particular, there is a transitive group of permutations of a countable
set which embeds in a power of $S_3$ but in no countable product of finite
groups. We use the nontrivial sign characters of an elementary abelian
$2$-group both to index the summands of an abelian normal subgroup
and to realize that subgroup as a group of functions.

Section~\ref{sec:algebra} applies the construction to the monoid and
algebra cases of \cite[Question~9.1]{Bergman}. For the algebra case we
bound the number of summands on which a finite-dimensional representation
can act nontrivially.

\section{The group and its finite quotients}\label{sec:group}

Let $H$ be the additive group of a vector space of dimension $\kappa$
over $\F_2$. As its elements have finite support in a basis, $|H|=\kappa$.
Let $X$ consist of the nontrivial homomorphisms $H\to\{1,-1\}$.
The values on a basis can be assigned independently, so $|X|=2^\kappa$.
Identifying the signs with $\F_3^\times$, set
\begin{equation}\label{eq:group}
 V=\bigoplus_{\chi\in X}\F_3 e_\chi,\qquad
 h\cdot e_\chi=\chi(h)e_\chi,\qquad G=V\rtimes H.
\end{equation}
Thus $(v,h)(w,k)=(v+h\cdot w,h+k)$. We identify $V$ and $H$ with their
copies in $G$. In multiplicative notation the conjugation rule becomes
\begin{equation}\label{eq:conj}
                   he_\chi h^{-1}=e_\chi^{\chi(h)}.
\end{equation}

Both $V$ and $H$ are abelian, so $G$ is metabelian. Every finite subset
of $G$ lies in a subgroup $V_0\rtimes H_0$, where $V_0$ is spanned by
finitely many $e_\chi$ and $H_0$ is a finite-dimensional subspace of $H$.
Indeed, every coordinate line is $H$-invariant. Such a subgroup is
finite. Since $G/V$ has exponent two and $V$ has exponent three, the
exponent of $G$ divides six. Elements of orders two and three occur,
so the exponent is six.

\begin{proposition}\label{prop:finite}
The group $G$ embeds as a subdirect product of $2^\kappa$ copies of
$S_3$. Every homomorphism $q:G\to Q$ to a finite group is trivial on
all but finitely many $e_\chi$. Consequently $r(G)=2^\kappa$.
\end{proposition}

\begin{proof}
For $\chi\in X$ define a permutation of $\F_3$ by
\[
             \pi_\chi(v,h)(z)=v_\chi+\chi(h)z,
             \qquad v=\sum_{\eta\in X}v_\eta e_\eta .
\]
The multiplication rule gives a homomorphism $\pi_\chi:G\to S_3$.
Its image contains all translations and the map $z\mapsto-z$, hence
is all of $S_3$. An element of the common kernel has every $v_\chi=0$
and every $\chi(h)=1$. Since the characters separate the points of $H$,
this element is the identity.

Now suppose $q(e_\chi)=q(e_\psi)=a$ for distinct $\chi,\psi\in X$.
Choose $h\in H$ with $\chi(h)\ne\psi(h)$. Conjugation by $q(h)$ and
\eqref{eq:conj} give $a=a^{-1}$. Also $a^3=1$, so $a=1$.
Thus the set
\[
                  D(q)=\{\chi\in X:q(e_\chi)\ne 1\}
\]
has cardinality at most $|Q|-1$. For a separating family the sets
$D(q)$ cover $X$. A union of fewer than $2^\kappa$ finite sets cannot
cover $X$, which proves the lower bound.
\end{proof}

For a finite $J\subseteq X$ write
\[
  \pi_J=(\pi_\chi)_{\chi\in J}:G\longrightarrow S_3^J,\qquad
  Q_J=\pi_J(G).
\]
The image $Q_J$ can be a proper subgroup of $S_3^J$. For example, if
$\chi,\psi,\chi\psi\in J$, the slope in the $\chi\psi$-coordinate is
the product of the slopes in the $\chi$- and $\psi$-coordinates.

\begin{proposition}\label{prop:factor}
For every homomorphism $q:G\to Q$ to a finite group there is a finite
$J\subseteq X$ such that $q$ factors through $\pi_J:G\to Q_J$.
\end{proposition}
\begin{proof}
By Proposition~\ref{prop:finite}, the restriction of $q$ to $V$ kills
all the coordinate lines outside the finite set $D(q)$. On $H$ the
kernel $L=\ker(q|_H)$ has finite codimension. Choose a basis of the
dual of $H/L$ over $\F_2$. Composing its members with the quotient map
and with $a\mapsto(-1)^a$ gives a finite set $J_0$ of characters of $H$
whose common kernel is $L$. If $L=H$ we take $J_0=\varnothing$.

Set $J=D(q)\cup J_0$. If $\pi_J(v,h)=1$, each affine map indexed by $J$
has zero translation part and slope one. Thus $v_\chi=0$ on $D(q)$
and $h\in L$. Hence $\ker\pi_J\subseteq\ker q$, as required.
\end{proof}

\section{The permutation degree}\label{sec:action}

\begin{proposition}\label{prop:action}
The group $G$ acts faithfully and transitively on $H\times\F_3$.
\end{proposition}
\begin{proof}
Associate to each $v\in V$ the function
\[
                    f_v(x)=\sum_{\chi\in X}v_\chi\chi(x)
                    \qquad(x\in H).
\]
The sum is finite. Suppose $f_v=0$ for some nonzero $v$ of minimal
support size. Since no character vanishes, the support contains distinct
$\chi,\psi$. Choose $h$ on which they differ. The relation
\[
 0=f_v(x+h)-\chi(h)f_v(x)
   =\sum_{\eta\in X}v_\eta\bigl(\eta(h)-\chi(h)\bigr)\eta(x)
\]
eliminates $\chi$ and retains $\psi$, contradicting minimality.
Thus $v\mapsto f_v$ is injective.

On $H\times\F_3$ put
\[
 T_h(x,z)=(x+h,z),\qquad S_v(x,z)=(x,z+f_v(x)).
\]
As $-h=h$, we have $f_v(x-h)=f_{h\cdot v}(x)$. Hence
$T_h S_v T_h^{-1}=S_{h\cdot v}$, and $(v,h)\mapsto S_vT_h$ defines an
action. If $S_vT_h$ is the identity then $h=0$ by the first coordinate,
and $f_v=0$ by the second. Thus $v=0$. The maps $T_h$ permute the
fibers of the first projection transitively, and each $S_{e_\chi}$
cycles the three points in every fiber.
\end{proof}

Two-point stabilizers give the reverse inequality $\mu(G)\ge\kappa$.

\begin{proposition}\label{prop:lower}
In any action of $G$ on a set $Y$ of cardinality less than $\kappa$,
some $e_\chi$ fixes every point of $Y$.
\end{proposition}
\begin{proof}
Assume $Y\ne\varnothing$. For $(x,y)\in Y^2$ let $H_{x,y}$ be the subgroup
of $H$ fixing both points. Its index is at most $|Y^2|<\kappa$, so
$\dim_{\F_2}(H/H_{x,y})<\kappa$ and $\dim_{\F_2}H_{x,y}=\kappa$.

Well-order $Y^2$ and choose $h_{x,y}\in H_{x,y}$ outside the span of
the earlier choices. This span has dimension at most $|Y^2|<\kappa$.
Extending the independent family to a basis of $H$ gives a single
$\chi\in X$ with $\chi(h_{x,y})=-1$ for all pairs.

Given $x\in Y$, set $y=e_\chi x$ and $h=h_{x,y}$. By \eqref{eq:conj},
\[
              e_\chi x=y=hy=he_\chi h^{-1}x=e_\chi^{-1}x.
\]
Thus $e_\chi^2$ fixes $x$. Since $e_\chi$ has order three, $e_\chi$ also
fixes $x$.
\end{proof}

Together with Proposition~\ref{prop:finite}, this proves
Theorem~\ref{thm:main}.

\section{Monoids and algebras}\label{sec:algebra}

The same $G$ answers the monoid part of \cite[Question~9.1]{Bergman}.
It embeds in the full transformation monoid on $\kappa$ points.
Its image in any finite monoid is a finite group, so
Proposition~\ref{prop:finite} applies to each coordinate.

For algebras a further argument is needed, since a finite-dimensional
algebra can have infinitely many units. Let $K$ be any field and write
$[g]$ for the basis element of $K[G]$ indexed by $g$. We use unital
representations and call a family separating if its kernels intersect
in zero.

For distinct $\chi,\psi\in X$, the element
$([e_\chi]-[1_G])([e_\psi]-[1_G])$ has four distinct terms and is
nonzero. Every map $K[G]\to K[S_3]$ induced by a single $\pi_\eta$
kills at least one factor. We use the joint projections $\pi_J$ below.

\begin{theorem}\label{thm:algebra}
Let $G$ be the group in \eqref{eq:group}. The group algebra $K[G]$
admits a faithful representation of dimension $\kappa$. The least size
of a separating family of finite-dimensional representations of $K[G]$
is $2^\kappa$.
\end{theorem}

\begin{proof}
Let $\Omega=H\times\F_3$ with the action of Proposition~\ref{prop:action}
and put $T=\coprod_{n\ge1}\Omega^n$. The diagonal action on each
$\Omega^n$ induces a representation on the vector space $K^{(T)}$
with basis $(\delta_t)_{t\in T}$. Its dimension is $|T|=\kappa$.

Let $a=\sum_{g\in S}c_g[g]\ne0$ have finite support $S$. For each
pair of distinct elements of $S$ choose a point of $\Omega$ on which
they differ. Form a tuple $t$ of these points, taking any one point
when $|S|=1$. The tuples $gt$ for $g\in S$ are pairwise distinct, so
\[
                  a\delta_t=\sum_{g\in S}c_g\delta_{gt}\ne0.
\]
Thus the representation is faithful.

Similarly, choose for each pair in $S$ a coordinate on which the two
elements differ. For the resulting finite set $J\subseteq X$, the map
$\pi_J$ is injective on $S$. Hence the image of $a$ in $K[Q_J]$ is
nonzero. Left multiplication by this image sends the identity to a
nonzero vector in $K[Q_J]$. The resulting representations on $K[Q_J]$,
indexed by the $2^\kappa$ finite subsets $J$ of $X$, therefore separate
$K[G]$.

For the lower bound fix a representation $\rho:K[G]\to\End_K(W)$
with $d=\dim_K W<\infty$, and set $A_\chi=\rho([e_\chi])$.
We shall prove that
\begin{equation}\label{eq:linear}
             \bigl|\{\chi\in X:A_\chi\ne I_W\}\bigr|\le 2^{d^2}-1.
\end{equation}
Choose $J\subseteq X$ so that the $A_\psi$ with $\psi\in J$ form
a basis of the span of all the $A_\chi$. Then $|J|\le d^2$.
Put $L=\bigcap_{\psi\in J}\ker\psi$. For $h\in L$, conjugation by
$\rho([h])$ fixes each basis operator by \eqref{eq:conj}, hence every
$A_\chi$ by linearity.

If $\chi$ is nontrivial on $L$, choose $h\in L$ with $\chi(h)=-1$.
Then $he_\chi h^{-1}=e_\chi^{-1}$ in $G$, whence
\[
        A_\chi=\rho([h])A_\chi\rho([h])^{-1}=A_\chi^{-1}.
\]
Together with $A_\chi^3=I_W$, this gives $A_\chi=I_W$ in every
characteristic. Thus each $\chi$ with $A_\chi\ne I_W$ factors through
$H/L$. Writing $C_2=\{1,-1\}$ for the group of signs, the map
\[
      H/L\longrightarrow C_2^J,\qquad h+L\longmapsto
      (\psi(h))_{\psi\in J}
\]
is injective. Hence $H/L$ has $\F_2$-dimension at most $|J|$ and
has at most $2^{|J|}-1$ nontrivial sign characters. This proves
\eqref{eq:linear}.

Each finite-dimensional representation therefore detects only finitely
many of the $2^\kappa$ nonzero elements $[e_\chi]-[1_G]$. A separating
family must have cardinality at least $2^\kappa$.
\end{proof}

An embedding of $K[G]$ into Bergman's product
$(\prod_{n\ge1}\End_K(K^n))^\kappa$ would give a separating family of
size at most $\kappa\cdot\aleph_0=\kappa<2^\kappa$ by coordinate
projection, contradicting Theorem~\ref{thm:algebra}.

\end{document}